\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{xurl}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\newcommand{\In}{\mathrm{In}}
\newcommand{\Mo}{\mathrm{Mo}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\begin{document}
\title{Pop shuffle queues of the in-shuffle and the Monge shuffle: a proof of a conjecture of Dimitrov}
\hypersetup{pdftitle={Pop shuffle queues of the in-shuffle and the Monge shuffle: a proof of a conjecture of Dimitrov},pdfauthor={Responsible person: Yufeng Liu}}
\author{Responsible person: Yufeng Liu\\
Hokkaido University\\
ORCID 0009-0006-8032-7848\\
\small (Primarily AI-generated text; no human author claimed)}
\date{Version 2, 26 December 2026}
\maketitle
\begin{abstract}
A pop shuffle queue is a sorting device in which the content of a queue can be rearranged by the permutations of a shuffling method, and every pop empties the queue. Dimitrov conjectured that the pop shuffle queues of the in-shuffle and of the Monge shuffle sort the same number of permutations of every size. We prove this conjecture and compute the generating function of these numbers, which is rational. The main step is a statement about repeated doubling modulo two decreasing sequences of odd numbers. The conjecture and the recurrence for the numbers are formalized in Lean~4.
\end{abstract}

\section{Introduction}
Dimitrov~\cite{dim} studied sorting devices that combine a queue with a shuffling method. Here is the version of the device that we need. A \emph{shuffling method} gives, for every $m\ge2$, a permutation of $m$ cards. The \emph{pop shuffle queue} of the method reads a permutation $\pi$ of $1,\dots,n$ from left to right. It has three operations.
\begin{itemize}
\item \emph{Push}: the next entry of the input enters at the end of the queue.
\item \emph{Shuffle}: if the queue contains $m\ge2$ entries, they are rearranged by the permutation of size $m$. Two shuffles in a row are not allowed.
\item \emph{Pop}: the whole content of the queue moves to the output, and its order does not change.
\end{itemize}
The device \emph{sorts} $\pi$ if some sequence of operations produces the output $1,2,\dots,n$.

We consider two methods. If the queue contains $c_1,c_2,\dots,c_{2j}$, where $c_1$ is the entry that would leave first, then the \emph{in-shuffle} and the \emph{Monge shuffle} change it to
\[
 c_{j+1},c_1,c_{j+2},c_2,\dots,c_{2j},c_j
 \qquad\text{and}\qquad
 c_{2j},\dots,c_4,c_2,c_1,c_3,\dots,c_{2j-1}.
\]
If the queue contains $2j+1$ entries, then the last entry $c_{2j+1}$ stays in its place, and the other entries move as above. Let $p_n^{\In}$ and $p_n^{\Mo}$ be the numbers of permutations of size $n$ that are sorted by the pop shuffle queues of these two methods. Dimitrov conjectured that these numbers are equal \cite[Conjecture~5.11]{dim} (Conjecture~30 in the journal version); in his terms, the two methods are \emph{Wilf-pop-equivalent}. He proved this for the permutations that can be sorted with a single pop, and he verified the conjecture for $n<20$. The conjecture was inspired by a connection between the two shuffles that is described in the book of Diaconis and Graham~\cite{dg}.

\begin{theorem}\label{thm:main}
$p_n^{\In}=p_n^{\Mo}$ for every $n\ge0$.
\end{theorem}

The two sets of permutations are different in general. For $n=4$, the permutations $2413$ and $4213$ are sorted only with the in-shuffle, and $2341$ and $3241$ are sorted only with the Monge shuffle. The proof also gives the numbers. We write $p_n$ for the common value.

\begin{theorem}\label{thm:gf}
\[
 \sum_{n\ge0}p_nx^n=\frac{1-3x^2}{1-x-4x^2+3x^3+x^4-2x^5}.
\]
Equivalently, $p_0,\dots,p_4$ are $1,1,2,3,7$, and
$p_n=p_{n-1}+4p_{n-2}-3p_{n-3}-p_{n-4}+2p_{n-5}$ for $n\ge5$.
\end{theorem}

The next values are $14$, $33$, $69$, $158$, $335$, $755$, and $1618$.

In Section~\ref{sec:normal} we replace every sequence of operations by a normal form. The number of normal forms does not depend on the method, and it is easy to compute. Both theorems follow if different normal forms sort different permutations. For the Monge shuffle this is short, and Dimitrov's proof uses the same idea. For the in-shuffle this was the open part. We prove it in Sections~\ref{sec:unique} and~\ref{sec:double}.

\section{Normal forms}\label{sec:normal}
Let $g_j(i)$ be the new position of the entry in position $i$ when a queue with $2j$ entries is shuffled. Then
\begin{equation}\label{eq:g}
 g_j^{\In}(i)\equiv 2i\pmod{2j+1},\qquad
 g_j^{\Mo}(i)=\begin{cases} j+1-i/2,& i\text{ even},\\ j+(i+1)/2,& i\text{ odd},\end{cases}
\end{equation}
with values in $\{1,\dots,2j\}$. If the queue has $2j+1$ entries, then the entries in positions $1,\dots,2j$ move in the same way.

A \emph{block} is a set of entries that leave the queue in the same pop, together with the shuffles that are made while they are in the queue. Consider a block with $m$ entries, and let $L=\lfloor m/2\rfloor$. For $1\le j\le L$, let $e_j$ be the number of shuffles that are made while the queue contains $2j$ or $2j+1$ entries. Then $e_j\in\{0,1,2\}$, and $e_L\le1$ if $m=2L$. The effect of the block is determined by $m$ and $e_1,\dots,e_L$: the entries number $2j-1$ and $2j$ of the block are moved by $g_j$ exactly $e_j$ times, then by $g_{j+1}$ exactly $e_{j+1}$ times, and so on, up to $g_L$. If $m=2L+1$, the last entry of the block does not move.

We call a block \emph{normal} if $e_1\ne2$ and one of the following holds:
\begin{itemize}
\item $m=1$;
\item $m=2L\ge2$ and $e_L=1$;
\item $m=2L+1\ge3$ and $e_L=2$.
\end{itemize}
So a normal block does not have $3$ entries. A \emph{normal form} of size $n$ is a sequence of normal blocks with $n$ entries in total.

\begin{lemma}\label{lem:normal}
Every permutation of size $n$ that can be sorted is sorted by a normal form of size $n$.
\end{lemma}
\begin{proof}
Since $g_1$ exchanges two entries, $g_1^2$ is the identity, and we can replace $e_1=2$ by $e_1=0$. Now suppose that a block with $m\ge2$ entries and $e_1\neq 2$ is not normal. Then $m=2L$ and $e_L=0$, or $m=2L+1$ and $e_L\le1$. In the second case we can make the shuffle that is counted by $e_L$, if there is one, when the queue contains $2L$ entries. So in both cases there is no shuffle after the last push. We pop the first $m-1$ entries before this push, and then we push and pop the last entry. The output does not change. By induction on $m$, we get a sequence of normal blocks.
\end{proof}

A normal form sorts exactly one permutation: $\pi(i)$ is the position in the output of the entry number $i$ of the input. Conversely, every normal form can be carried out by the device, because the shuffles that are counted by $e_j=2$ are separated by a push.

\begin{proposition}\label{prop:unique}
For the in-shuffle and for the Monge shuffle, different normal forms of the same size sort different permutations.
\end{proposition}

\begin{proof}[Proof of Theorems~\ref{thm:main} and~\ref{thm:gf} from Proposition~\ref{prop:unique}]
By Lemma~\ref{lem:normal} and Proposition~\ref{prop:unique}, both $p_n^{\In}$ and $p_n^{\Mo}$ are equal to the number of normal forms of size $n$. This proves Theorem~\ref{thm:main}. Let $b_m$ be the number of normal blocks with $m$ entries. Then $b_1=b_2=1$ and $b_3=0$. For $L\ge2$ we have $b_{2L}=b_{2L+1}=2\cdot3^{L-2}$, since $e_L$ is fixed, there are two choices for $e_1$, and there are three choices for each of $e_2,\dots,e_{L-1}$. Hence
\[
 \sum_{m\ge1}b_mx^m=x+x^2+\frac{2x^4+2x^5}{1-3x^2},
\]
and $\sum_n p_nx^n$ is the inverse of $1-\sum_m b_mx^m$, which gives the formula in Theorem~\ref{thm:gf}.
\end{proof}

\noindent\textbf{Remark.} Let $p_m^1$ be the number of permutations of size $m$ that can be sorted with a single pop. Clearly $p^1_2=2$. By~\cite[Theorem~5.12]{dim}, $p^1_3=2$ and $p^1_4=4$, and $p^1_m=3p^1_{m-2}$ for $m\ge5$. So $b_{2j+1}=\frac13p^1_{2j+1}$ for $j\ge2$, and $b_{2j}=\frac12p^1_{2j}$ for $j\ge1$. It follows that the inequality (8) in~\cite{dim} for the in-shuffle is an equality. The equation (10) in~\cite{dim} for the Monge shuffle needs an additional factor $\frac12$ on the right side: for $n=2$, the left side is $1$ and the right side is $p^1_2\,p_0=2$. With this factor, (10) holds, and the same equation holds for the in-shuffle.

\section{The last block}\label{sec:unique}
It is enough to show that the permutation determines the size of the last block of a normal form. Indeed, suppose that the last block has $m$ entries and $L=\lfloor m/2\rfloor$. The other blocks act on the first $n-m$ entries, so we can use induction for them. In the last block, the entry number $2L$ is moved only by $g_L$, and it goes to $g_L^{e_L}(2L)$. The positions $g_L^{e}(2L)$ for $e=0,1,2$ are
\begin{equation}\label{eq:top}
 2L,\ 2L-1,\ 2L-3\quad\text{for the in-shuffle},\qquad
 2L,\ 1,\ L+1\quad\text{for the Monge shuffle}.
\end{equation}
They are different if $L\ge2$, and the first two are different if $L=1$. So $e_L$ is determined. We apply the inverse of $g_L^{e_L}$ and find $e_{L-1},\dots,e_1$ in the same way.

We now determine the size of the last block. We number the entries of the input by $1,\dots,n$. By~\eqref{eq:top}, entry $n$ keeps its position if the last block has an odd number of entries, and it does not keep its position otherwise.

\medskip\noindent\emph{The Monge shuffle.} If the last block has $2L$ entries, then entry $n$ goes to position $n-2L+1$, and this determines $L$. If the last block has $2L+1\ge5$ entries, then entry $n-1$ goes to position $n-L$, and entry $n-2$ goes to $2L$ and then to $1$ in the block, so it goes to position $n-2L$. The first of these facts determines $L$. It remains to distinguish this case from the case in which the last block has one entry. In that case, let $u$ be the block before the last one; it exists if $n\ge2$. If $u$ has an odd number of entries, then entry $n-1$ keeps its position. If $u$ has $2K$ entries, then entry $n-1$ goes to position $n-2K$, and entry $n-2$ goes to position $n-1$. So the permutation is not the same as before.

\medskip\noindent\emph{The in-shuffle.} If the last block has an even number of entries, then entry $n$ goes to position $n-1$. If the last block has at least $5$ entries and their number is odd, then entry $n$ keeps its position and entry $n-1$ goes to position $n-4$. If the last block has one entry, then entry $n$ keeps its position, and entry $n-1$, if it exists, goes to position $n-1$ or $n-2$. So the permutation determines which of the three cases holds. The following proposition shows that it also determines the number of entries in the first two cases.

\begin{proposition}\label{prop:double}
Let $1\le L<K$, and let $\varepsilon\in\{0,1\}$. Consider two normal forms of the same size for the in-shuffle whose last blocks have $2L+\varepsilon$ and $2K+\varepsilon$ entries. Then they sort different permutations.
\end{proposition}

\section{Doubling modulo decreasing odd numbers}\label{sec:double}
In this section we prove Proposition~\ref{prop:double}. We call the two last blocks $Q$ and $P$, where $Q$ is the smaller one. If $\varepsilon=1$, we ignore the last entry, which does not move. We count positions from the end: if the queue contains $2j$ entries, then the \emph{co-position} of the entry in position $i$ is $2j+1-i$. By~\eqref{eq:g}, a shuffle of $2j$ entries replaces the co-position $x$ by the residue of $2x$ modulo $2j+1$. When two new entries are pushed, they get the co-positions $1$ and $2$, and all other co-positions increase by $2$.

We number the sizes of the queue from the largest one. The \emph{level} $i$ of $Q$ is the time at which the queue contains $2(L-i)$ entries, and the level $i$ of $P$ is the time at which it contains $2(K-i)$ entries. Let $d_i$ and $e_i$ be the numbers of shuffles at level $i$ in $Q$ and in $P$. Let
\[
 M=2L+1,\qquad M'=2K+1=M+2r,\qquad r\ge1 .
\]
So a shuffle at level $i$ is a doubling modulo $M-2i$ in $Q$ and modulo $M'-2i$ in $P$. Both blocks are normal, so $d_0=e_0=1+\varepsilon$, and if $L=1$, then $d_0=1$. The entries that are pushed at level $n<L$ of $Q$ have the same numbers in the input as the entries that are pushed at level $n$ of $P$. Suppose that the two normal forms sort the same permutation. Then these entries have the same final co-positions in $Q$ and $P$. We call this fact $A_n$, and we derive a contradiction from $A_0,\dots,A_{L-1}$.

\subsection*{A linear formula}
Let $n\ge1$, and suppose that $d_i=e_i$ for all $i<n$. We look at the doublings at the levels $n-1,\dots,0$. Let $D=d_0+\dots+d_{n-1}$ be their number, and let
\[
 G=2^{D},\qquad X=\sum_{i=0}^{n-2}2^{d_0+\dots+d_i}.
\]
For $0\le s<D$, let $\ell(s)$ be the level of the doubling that is followed by exactly $s$ later doublings. In particular $\ell(0)=0$. For $0\le w<G$, we write $w$ as a sum of different powers of $2$ and put
\[
 T(w)=\sum_{s}2^{s+1}\ell(s),
\]
where the sum is over the numbers $s$ for which $2^s$ appears in $w$.

\begin{lemma}\label{lem:linear}
Let $x$ be the co-position of an entry of $Q$ after the shuffles at level $n$. Then its final co-position is
\begin{equation}\label{eq:F}
 F(x)=Gx+2G+2X-wM+T(w)
\end{equation}
for some $w$ with $0\le w<G$. The same formula holds for $P$ with $M'$ in place of $M$ and with the same $G$, $X$, and $T$.
\end{lemma}
\begin{proof}
Without reductions, $x$ is doubled $D$ times, and the number $2$ that is added before the shuffles at level $i$ is doubled $d_0+\dots+d_i$ times. This gives $Gx+2G+2X$. If the doubling with $s$ later doublings is followed by a reduction, then we subtract $M-2\ell(s)$, and this contributes $-2^s(M-2\ell(s))$ to the final value. We let $w$ be the sum of the numbers $2^s$ over all reductions.
\end{proof}

If $G\ge4$, let $p=\ell(1)$, and if $G\ge8$, let $q=\ell(2)-\ell(1)$. We use the following facts.
\begin{enumerate}
\item[(F1)] $X\ge2(n-1)$ and $T(w)\le wX$.
\item[(F2)] $T(2v+1)=T(2v)$, $T(2)=4p$, $T(4)=8p+8q$, $T(6)=T(4)+T(2)$, and $T(10)=T(8)+T(2)$, whenever these numbers are defined.
\item[(F3)] If $w\equiv2\pmod4$, then $F(x)\ge2+4p$. If $w\equiv4\pmod8$, then $F(x)\ge4+4p+8q$.
\item[(F4)] Let $G\ge8$. Then $X\ge2p+4q$ and $4X\ge G$. If $G=16$, then $X\ge2p+4$. If $G\ge32$, then $4X\ge G+8p+16q$.
\end{enumerate}
For (F1), every term of $X$ is at least $2$, and $2\ell(s)\le2(n-1)$. (F2) is clear from the definition and from $\ell(0)=0$. For (F3), let $w\equiv2\pmod4$. Then there is a reduction after the last doubling but one, at level $p$, and the value after it is at least $1$. After that, $2$ is added $p$ times, and there is one doubling without a reduction, at level $0$. So the final value is at least $2(1+2p)$. If $w\equiv4\pmod8$, then in the same way the final value is at least $2(2(1+2q)+2p)$. For (F4), the terms of $X$ are the partial products $2^{d_0+\dots+d_i}$ for $i\le n-2$. The first $p$ of them are $2$, and the next $q$ of them are $4$. Every partial product is at most $4$ times the partial product before it, and the last one, for $i=n-1$, is $G$. So some term of $X$ is at least $G/4$ and less than $G$. If $G\ge32$, then this term is at least $8$ and is not among the first $p+q$ terms. If $G=16$, then this term is $4$ or $8$.

\subsection*{The first difference}
\begin{lemma}\label{lem:first}
Let $1\le n<L$, let $d_i=e_i$ for all $i<n$, and let $2G+2X<M$. If $A_n$ holds, then one of the following is true:
\begin{enumerate}
\item[\textup{(a)}] $d_n=e_n$ and $2^{d_n+1}G+2G+2X<M$;
\item[\textup{(b)}] $d_n=1$, $e_n=2$, $r=G\ge4$, $2M+2\le6G+2X$, and $M-2n\ge7$.
\end{enumerate}
\end{lemma}
\begin{proof}
The two entries that are pushed at level $n$ have the co-positions $c\in\{1,2\}$. Let first $G\ge8$. Then $M-2n>8$, so there is no reduction at level $n$, and the co-positions after the shuffles at level $n$ are $x=2^{d_n}c$ in $Q$ and $x'=2^{e_n}c$ in $P$. Let $V$ be the common final co-position. By Lemma~\ref{lem:linear},
\begin{equation}\label{eq:V}
 V=Gx+2G+2X-wM+T(w)=Gx'+2G+2X-w'(M+2r)+T(w'),\qquad 1\le V<M .
\end{equation}
From $V\ge1$, $M>2G+2X$, and $T(w)\le wX$ we get $2w\le x+1$, and in the same way $2w'\le x'+1$. So there are only finitely many possibilities for $x,x',w,w'$. For each of them, \eqref{eq:V} and the facts (F1)--(F4) are linear conditions on the integers $G,X,M,r,p,q,V$. For most of the pairs $(d_n,e_n)$, they have no solution. If $d_n=e_n$, then the solutions have $w=w'=0$ for $c=2$, and this gives (a). The only other pair with a solution is $(d_n,e_n)=(1,2)$. Its solution has $w=w'=1$ for $c=1$ and $w=w'=2$ for $c=2$. Then~\eqref{eq:V} gives $2G=4G-2r$, so $r=G$. For $c=2$ we have $V=6G+2X-2M+4p$, and $V\ge2+4p$ by (F3), so $2M+2\le6G+2X$.

If $G=2$, then $X=2(n-1)$, and if $G=4$, then $X=2p+4t-4$ and $n=p+t$ with $t\ge1$, where $t-1$ is the number of terms of $X$ that are equal to $4$. In these cases, there can also be reductions at level $n$, but the numbers of cases remain finite, and the same argument works. For $G=2$, only (a) is possible.
\end{proof}

\subsection*{The next two levels}
\begin{lemma}\label{lem:next}
In case \textup{(b)} of Lemma~\ref{lem:first}, the statements $A_{n+1}$ and $A_{n+2}$ are not both true.
\end{lemma}
\begin{proof}
Since $M-2n\ge7$, the levels $n+1$ and $n+2$ exist in $Q$. Let $G\ge8$. As before, there are no reductions at the levels $n$, $n+1$, and $n+2$ for the entries that we use. An entry that is pushed at level $n+1$ with co-position $c$ has the co-positions
\[
 x=2(2^{d_{n+1}}c+2),\qquad x'=4(2^{e_{n+1}}c+2)
\]
after the shuffles at level $n$. Again \eqref{eq:V} holds, with $r=G$, and we have the additional condition $2M+2\le6G+2X$. For $c=1$ the solutions are as follows.
\begin{itemize}
\item $(x,x')=(6,12)$ with $w=w'=3$, where $d_{n+1}=e_{n+1}=0$;
\item $(x,x')=(8,16)$ with $w=w'=4$, where $d_{n+1}=e_{n+1}=1$.
\end{itemize}
The other seven pairs have no solution. If $d_{n+1}=e_{n+1}=1$, then the entry with $c=2$ gives $(x,x')=(12,24)$, and this pair has no solution. So $d_{n+1}=e_{n+1}=0$. For $c=2$ we get $(x,x')=(8,16)$ with $w=w'=4$. From $V\ge1$ in the case $w=3$ and from (F3) in the case $w=4$ we get
\begin{equation}\label{eq:extra}
 3M+1\le8G+2X+4p,\qquad 4M+4+4p+8q\le10G+2X+8p+8q .
\end{equation}
Now consider an entry that is pushed at level $n+2$ with co-position $c$. After the shuffles at level $n$, its co-positions are
\[
 x=2(2^{d_{n+2}}c+4),\qquad x'=4(2^{e_{n+2}}c+4).
\]
We use~\eqref{eq:V} and~\eqref{eq:extra}. For $c=1$, the only pairs with solutions are $(10,20)$ with $w=w'=5$ and $(16,32)$ with $w=w'=8$. In these cases $d_{n+2}=e_{n+2}$, which is $0$ or $2$, and the entry with $c=2$ gives $(12,24)$ or $(24,48)$. In the second case, $8=w<G$, so $G\ge16$ and $M-2n>24$, and again there is no reduction at level $n$. These two pairs have no solution.

Let $G=4$. Then $2G+2X<M$ and $2M+2\le6G+2X$ imply $X\le2$. So $X=0$ and $M\in\{9,11\}$, or $X=2$ and $M=13$. In these cases one checks directly that $A_{n+1}$ is false.
\end{proof}

The statements that some pairs have no solution are finite systems of linear inequalities. We did not write out these systems here. They are part of the formal proof (Section~\ref{sec:lean}), which has one lemma for each pair $(x,x')$ in the proof of Lemma~\ref{lem:next}.

\begin{proof}[Proof of Proposition~\ref{prop:double}]
Suppose that $A_0,\dots,A_{L-1}$ hold. First let $2^{d_0+1}\ge M$. Then $d_0=1$ and $M=3$, or $d_0=2$ and $M\in\{5,7\}$. The entry with co-position $2$ at level $0$ has the final co-position $1$, $3$, or $1$ in $Q$, respectively. In $P$, its final co-position is $4$ if $d_0=1$. If $d_0=2$, it is $1$ for $M'=7$ and $8$ for $M'\ge9$. So $A_0$ is false, a contradiction.

Now let $2^{d_0+1}<M$. For $n=1$ we have $G=2^{d_0}$ and $X=0$, so $2G+2X<M$. We apply Lemma~\ref{lem:first} for $n=1,2,\dots$ In case (a), the numbers $G$ and $X$ for $n+1$ are $2^{d_n}G$ and $X+G$, so the condition $2G+2X<M$ holds again for $n+1$. If case (a) holds for all $n<L$, then $2G+2X<M$ holds for $n=L$. But $G\ge2$ and $X\ge2(L-1)$, so $4L<2L+1$, a contradiction. So case (b) holds for some $n$. Since $M-2n\ge7$, we have $n+2<L$, and Lemma~\ref{lem:next} gives a contradiction.
\end{proof}

This completes the proof of Proposition~\ref{prop:unique}, and so of Theorems~\ref{thm:main} and~\ref{thm:gf}.

\section{The formal proof}\label{sec:lean}
\begin{sloppypar}
Theorem~\ref{thm:main} and the recurrence and the initial values in Theorem~\ref{thm:gf} are formalized in Lean~4. The files are in the commit \texttt{23bb1746839f21}\allowbreak\texttt{fa87c918b0744}\allowbreak\texttt{358caf2e4653a} of the public repository \url{https://github.com/wray-lee/oeis-conjectures-lean}. They were compiled with Lean \texttt{v4.36.0} and Mathlib \texttt{v4.36.0} \cite{lean,mathlib}. The main statements are as follows, with some symbols written in ASCII.
\end{sloppypar}
{\small
\begin{verbatim}
theorem ShQ.wilf_pop_equivalent (n : Nat) :
    (SortSet inShuffle n).ncard = (SortSet mongeShuffle n).ncard

theorem ShQ.card_rec (n : Nat) :
    (SortSet inShuffle (n + 5)).ncard
        + 3 * (SortSet inShuffle (n + 2)).ncard
        + (SortSet inShuffle (n + 1)).ncard =
      (SortSet inShuffle (n + 4)).ncard
        + 4 * (SortSet inShuffle (n + 3)).ncard
        + 2 * (SortSet inShuffle n).ncard
\end{verbatim}
}
\begin{sloppypar}
\texttt{SortSet s n} is the set of permutations of $1,\dots,n$, written as lists, that are sorted by the pop shuffle queue whose shuffle of $m$ entries is the permutation \texttt{s m}. The device is defined by the relation \texttt{Step} between configurations, which has one constructor for each of the three operations. A configuration consists of the input, the queue, the output, and a mark that says if the last operation was a shuffle. The sets are finite (\texttt{sortSet\_finite}), so \texttt{ncard} is the usual number of elements. Lemma~\ref{lem:normal} is part of \texttt{sortSet\_eq}, Proposition~\ref{prop:unique} is \texttt{Meth.uniq} together with \texttt{lastEq\_in} and \texttt{lastEq\_mo}, and the main part of Proposition~\ref{prop:double} is \texttt{no\_agree}. Lemma~\ref{lem:first} is \texttt{first}, Lemma~\ref{lem:next} is \texttt{Sit.false}, and the linear systems are solved by the tactic \texttt{omega}.
\end{sloppypar}

The proof is in the files \path{Proofs/ShCore.lean}, \path{ShFirst.lean}, \path{ShLate.lean}, \path{ShComb.lean}, \path{ShRuns.lean}, \path{ShLast.lean}, \path{ShIn.lean}, \path{ShQueue.lean}, \path{ShDev.lean}, \path{ShMain.lean}, and \path{ShCount.lean}. The file \path{Proofs/Check/PopShuffle.lean} prints the axioms: only \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. There is no \texttt{sorry}, \texttt{native\_decide}, or custom axiom.

We also simulated the two devices on all permutations of size $n\le7$, and the numbers agree with Theorem~\ref{thm:gf}. We searched for earlier proofs on 26 December 2026 (papers that cite~\cite{dim}, arXiv, Zenodo, GitHub, and the web) and did not find any.

\section*{Acknowledgments}
This note and the accompanying Lean formalization are primarily AI-generated (produced with Claude, Anthropic) under the direction of the responsible person, Yufeng Liu (Hokkaido University, ORCID \texttt{0009-0006-8032-7848}); no human author is claimed.

\end{document}